\documentclass[11pt]{amsart}
\IfFileExists{lmodern.sty}%
  {\usepackage[T1]{fontenc}\usepackage{lmodern}\usepackage{microtype}}%
  {\usepackage[expansion=false]{microtype}}
\usepackage{amssymb,mathtools}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Irrationality exponents of Gamma values at rational points},pdfauthor={Sean Litsey}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\cP}{\mathcal P}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\CS}{\mathrm{CS}}
\newcommand{\lean}[1]{\nolinkurl{#1}}

\begin{document}

\title[Irrationality exponents of Gamma values]{Irrationality exponents of Gamma values at rational points}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{December 13, 2026}



\begin{abstract}
Let $x$ be a rational number that is not an integer, with reduced denominator $q$. OpenAI's
Lean-verified theorems on Gamma values modulo periods show that $\Gamma(x)$ is transcendental. We prove
that its irrationality exponent is at most $2q$. In particular
$\mu(\sqrt\pi)\le4$, $\mu(\Gamma(1/3))\le6$, $\mu(\Gamma(1/4))\le8$ and $\mu(\Gamma(1/6))\le12$. The best
previous bounds for $\Gamma(1/4)$ and $\Gamma(1/3)$ were of order $10^{20}$. More generally, let $\xi$ be a
real number of the form $\alpha$ times a product of the numbers $\Gamma(x_i)$ with integer exponents $m_i$,
where $\alpha$ is a nonzero algebraic number and the $x_i$ are rational. Let $n$ be the denominator of
$\sum_i m_ix_i$. If $n\ge2$, then $\xi$ is transcendental by OpenAI's theorems, and we prove $\mu(\xi)\le2n$. If $n=1$ and $\xi$ is
irrational, then $\mu(\xi)=2$. The number $n$ is the least positive integer $k$ for which $\xi^k$ is a
quotient of Kontsevich--Zagier periods. This gives exponent $2$ for every beta value $B(x,y)$ with $x,y$
rational and not integers, for every nonzero integer power of the lemniscate constant, and for eleven
Chowla--Selberg quotients studied by Cohen and Zudilin. Part of this was known. The exponent of the
lemniscate constant itself is due to Chudnovsky, and Kadlec treated the symmetric beta values. The proof
combines OpenAI's Lean-verified theorem that every irrational real curve period has irrationality exponent
$2$ with a period of the Fermat curve, an elementary computation with Gamma monomials, and OpenAI's
Lean-verified theorems on Gamma values modulo periods.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The result}
The \emph{irrationality exponent} $\mu(\xi)$ of a real number $\xi$ is the supremum of the real numbers $w$
for which the inequality
\[
 0<\left|\xi-\frac pq\right|<q^{-w}
\]
has infinitely many solutions in integers $p$ and $q\ge1$. Every irrational number has $\mu(\xi)\ge2$, by
Dirichlet's approximation theorem. Roth proved that $\mu(\xi)=2$ for every irrational algebraic number
\cite{Roth55}. An \emph{irrationality measure} for $\xi$ is an upper bound for $\mu(\xi)$.

Powers of Gamma values at rational points are periods. Euler's integral gives $\Gamma(1/2)^2=\pi$, and
more generally $\Gamma(a/q)^q$ is a period for all positive integers $a$ and $q$
\cite[Section~3]{Waldschmidt2006}. In December 2026 OpenAI proved, with a Lean formalization, that every
irrational real number in a certain field $F$ of periods has irrationality exponent $2$ \cite{OpenAICurve}.
The field $F$ is generated over the algebraic numbers by iterated integrals of algebraic one-forms along paths
with algebraic endpoints on smooth affine curves over $\Qbar$ (Section~\ref{sec:field}). The same
release shows that $\Gamma(x)$ itself is not a quotient of periods when $x\in\Q\setminus\Z$. It
determines the degree of $\Gamma(x)$ over the field $\Frac(\cP)$ of quotients of Kontsevich--Zagier periods
\cite{KontsevichZagier,OpenAIKZ} (Section~\ref{sec:kz}). We determine how much of the Gamma function these
theorems reach.

\begin{theorem}\label{thm:main}
Let $x_1,\ldots,x_r$ be rational numbers, none of them an integer $\le0$, let $m_1,\ldots,m_r$ be integers,
and let $\alpha$ be a nonzero real algebraic number. Put
\[
 \xi=\alpha\prod_{i=1}^r\Gamma(x_i)^{m_i},\qquad s=\sum_{i=1}^r m_ix_i,
\]
and let $n$ be the least positive integer with $ns\in\Z$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\xi^n\in F$. The number $\xi$ has degree $n$ over $\Frac(\cP)$, and $n$ is the least positive integer
$k$ with $\xi^k\in F$.
\item If $s\notin\Z$, then $\xi$ is transcendental \textup{(}by \cite{OpenAIKZ}\textup{)} and $\mu(\xi)\le2n$.
\item If $s\in\Z$ and $\xi$ is irrational, then $\mu(\xi)=2$.
\end{enumerate}
\end{theorem}

The number $n$ is the order of $s$ in $\Q/\Z$. It does not change when an $x_i$ is replaced by $x_i+1$, in
accordance with $\Gamma(x+1)=x\Gamma(x)$. We call the products $\prod_i\Gamma(x_i)^{m_i}$ \emph{Gamma
monomials}. By part~(a), no power $\xi^k$ with $k<n$ lies in $F$. So $2n$ is the best bound that
Lemma~\ref{lem:power} can give by applying OpenAI's theorem to a power of $\xi$. The degree in~(a) and the
transcendence in~(b) rest on OpenAI's Lean theorems on Gamma values modulo periods \cite{OpenAIKZ}
(Theorem~\ref{thm:kz} and Lemma~\ref{lem:kzmono}). They do not use the inclusion $F\subseteq\Frac(\cP)$ of
Proposition~\ref{prop:FinK}. That inclusion is needed only for the last assertion of~(a), that no power $\xi^k$
with $k<n$ lies in $F$. For a single value the theorem reads as follows.

\begin{corollary}\label{cor:single}
Let $x\in\Q\setminus\Z$ have reduced denominator $q$. Then $\Gamma(x)$ is transcendental
\textup{(}by \cite{OpenAIKZ}\textup{)} and $\mu(\Gamma(x))\le2q$. In particular
\[
 \mu(\sqrt\pi)\le4,\qquad \mu(\Gamma(1/3))\le6,\qquad \mu(\Gamma(1/4))\le8,\qquad \mu(\Gamma(1/6))\le12,
\]
and the same bounds hold for $\Gamma(2/3)$, $\Gamma(3/4)$ and $\Gamma(5/6)$ and for all integer translates
of these arguments.
\end{corollary}

When $s$ is an integer the theorem gives the exponent exactly.

\begin{corollary}\label{cor:two}
The following numbers have irrationality exponent $2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The beta values $B(x,y)=\Gamma(x)\Gamma(y)/\Gamma(x+y)$ for all $x,y\in\Q\setminus\Z$ with
$x+y\notin\Z_{\le0}$.
\item The numbers $\Gamma(1/3)^3/\pi$ and $\Gamma(1/4)^4/\pi$, and the numbers $\alpha\varpi^n$ for every
nonzero real algebraic $\alpha$ and every integer $n\ne0$, where
\[
 \varpi=2\int_0^1\frac{dt}{\sqrt{1-t^4}}=\frac{\Gamma(1/4)^2}{2\sqrt{2\pi}}
\]
is the lemniscate constant.
\item The eleven numbers $\alpha\CS(D)$ of Cohen and Zudilin \cite[Theorem~6.2]{CohenZudilin} with
$D\in\{-3,-4,-7,-8,-19,-43,-67,-163\}$. Here $\CS(D)$ is the Chowla--Selberg quotient
\eqref{eq:CS} and $\alpha$ is a real algebraic number.
\end{enumerate}
\end{corollary}

\emph{What is new.} Part of Corollary~\ref{cor:two} was known. The exponent of $\varpi$ is due to
G.~V.~Chudnovsky \cite{Chudnovsky26} and also follows from Anand's theorem on elliptic logarithms of CM curves
\cite{Anand2026}. D.~V. and G.~V.~Chudnovsky proved exponent $2$ for every nonzero real period of a CM elliptic
curve over $\Q$ taken with a rational invariant differential \cite[Theorem~A]{ChudCM26}. This includes
$\Gamma(1/3)^3/\pi$, which is twice the real period of $y^2=x^3-16$ with the differential $dx/y$. For
$q\in\{2,3,4,6\}$ every beta value $B(a/q,b/q)$ is an algebraic multiple of $\pi$, of $P$ or of $\pi/P$, with
$P=\varpi$ for $q=4$ and $P=\Gamma(1/3)^3/\pi$ for $q=3,6$. Kadlec proved exponent $2$ for $B(a/b,a/b)$ and
$\pi/B(a/b,a/b)$ \cite{Kadlec2026beta}. None of these statements allows an irrational algebraic factor in front
of the period, which Theorem~\ref{thm:main} does. For powers of the lemniscate constant, \cite[Theorem~B]{ChudCM26}
gives only $\mu(\varpi^n)\le Cn\log(2n)$ with an absolute constant $C$ of order $10^{10}$ or more.
We obtain exponent $2$ for $\Gamma(1/4)^4/\pi=8\varpi^2$ and for all $\varpi^n$ with $n\ge2$. We know of no
earlier statement of exponent $2$ for these numbers, for an irrational algebraic multiple of a period, or for
beta values with $q\ge5$ outside Kadlec's cases. The bounds $\mu(\Gamma(x))\le2q$ for $q\ge3$ are new. For
$q\notin\{2,3,4,6\}$ even the transcendence of $\Gamma(x)$ is recent. It follows from OpenAI's Lean theorem on
the degree of $\Gamma(x)$ over $\Frac(\cP)$ \cite{OpenAIKZ}. For
$\sqrt\pi$ the bound $4$ follows at once from $\mu(\pi)=2$ \cite{OpenAIPi2026} and Lemma~\ref{lem:power}.

OpenAI's theorems used here are formalized in Lean. The deductions in this paper are short, and we have not formalized
them. The use of AI in this work is disclosed at the end of the paper.

\subsection{Background}
Lindemann proved that $\pi$ is transcendental \cite{Lindemann1882}, so $\Gamma(1/2)=\sqrt\pi$ is
transcendental. Schneider proved that $B(a,b)$ is transcendental for rational $a$ and $b$ such that $a$, $b$
and $a+b$ are not integers \cite{Schneider1941}, \cite[Theorem~12]{Waldschmidt2006}. Chudnovsky proved that
$\pi$ and $\Gamma(1/4)$ are algebraically independent, and that $\pi$ and $\Gamma(1/3)$ are algebraically
independent \cite{Chudnovsky1976}, \cite[Theorem~14]{Waldschmidt2006}. It follows that $\Gamma(1/6)$ is also
transcendental. Waldschmidt's survey \cite{Waldschmidt2006} records that no other value of $\Gamma$ at a
rational point was known to be transcendental. Nesterenko proved that $\pi$, $e^\pi$ and $\Gamma(1/4)$ are
algebraically independent \cite{Nesterenko1996}, \cite[Theorem~17]{Waldschmidt2006}.

\emph{Irrationality measures.} Bruiltet obtained the first irrationality measures for $\Gamma(1/4)$ and
$\Gamma(1/3)$, from a measure of simultaneous approximation for periods and quasi-periods of elliptic
curves. His exponents are $10^{143}$ and $10^{151}$ \cite{Bruiltet2002}. Basu proved the exponents
$9.10\cdot10^{20}$ for $\Gamma(1/4)$ and $4.87\cdot10^{20}$ for $\Gamma(1/3)$ in a complete Lean
formalization, and $7.02\cdot10^{20}$ and $3.19\cdot10^{20}$ with an additional interval-arithmetic
certificate \cite{Basu2026}. Du lowered the exponent for $\Gamma(1/4)$ to $6.77\cdot10^{20}$, in Lean, on
top of Basu's formalization \cite{Du2026}. All these measures are effective. Cohen and Zudilin found
continued fractions for Chowla--Selberg gamma quotients and proved irrationality measures for twenty of
them \cite{CohenZudilin}. One consequence is $\mu(\Gamma(1/3)/\Gamma(2/3))<16.644$
\cite[Remark~6.3]{CohenZudilin}. We know of no earlier measure for $\Gamma(1/6)$.

\emph{Recent results.} Since September 2026 a series of new results in this area has appeared, several of
them obtained with AI systems. In October 2026 OpenAI proved that $\mu(\pi)=2$ \cite{OpenAIPi2026}.
G.~V.~Chudnovsky proved that the lemniscate constant $\varpi$ has exponent $2$ \cite{Chudnovsky26}. Together with
D.~V.~Chudnovsky he proved that the same holds for every nonzero real period of an elliptic curve over $\Q$ with
complex multiplication and a rational invariant differential \cite{ChudCM26}. Anand formalized in Lean that
real elliptic logarithms of such points on CM curves have exponent $2$ \cite{Anand2026}. Kadlec proved, by a
different method, that $\mu(B(a/b,a/b))=\mu(\pi/B(a/b,a/b))=2$ for reduced fractions $a/b\in(0,1/2)$ with
$b=4$ or $4\nmid b$, with applications to asymmetric beta values on Fermat quotient curves
\cite{Kadlec2026beta}. In December 2026 OpenAI proved the theorem on curve periods used here
\cite{OpenAICurve}. It contains the result for $\pi$, which lies in $F$, and the results of the Chudnovskys
(Remark~\ref{rem:elliptic}). The same release proves in Lean that $\Gamma(x)$ has degree equal to the
denominator of $x$ over $\Frac(\cP)$ \cite{OpenAIKZ}. So $\Gamma(x)$ is transcendental for every
$x\in\Q\setminus\Z$.

\emph{Gamma values modulo periods.} OpenAI's Lean formalization of 12 December 2026 contains a
multiplication table for Gamma values modulo Kontsevich--Zagier periods. It proves that
$[\Frac(\cP)(\Gamma(x)):\Frac(\cP)]$ is the denominator of $x$ for every $x\in\Q$ \cite{OpenAIKZ}. We state
these results in Section~\ref{sec:kz}. On 13 December 2026 Stander \cite[Theorem~1]{Stander2026} and Zhang
and Yang \cite[Corollary~6.1]{ZhangYang2026} gave paper proofs that a Gamma monomial
$\prod_i\Gamma(x_i)^{m_i}$ has degree $n$ over $\Frac(\cP)$, with $n$ as in Theorem~\ref{thm:main}. Zhang and
Yang treat arguments in $(0,1)$. Both proofs start from OpenAI's period orbit theorem
\cite[Theorem~7.3]{OpenAIMono}. From the same theorem Goel proves the Rohrlich--Lang conjecture on the
transcendence degree of $\Q(\pi,\Gamma(1/N),\ldots,\Gamma((N-1)/N))$ \cite{Goel2026RL}, and shows that
$\sqrt\pi$ is not a quotient of periods \cite{Goel2026NP}. These results concern algebraic relations, not
approximation.

\subsection{The method}
OpenAI's theorem applies only to elements of $F$. A Gamma value $\Gamma(x)$ with $x\in\Q\setminus\Z$ does not
lie in $F$, since it is not even a quotient of periods. The task is therefore to find which powers of Gamma
monomials lie in $F$, to pass an exponent bound from $\xi^n$ back to $\xi$, and to show that $\xi$ is
irrational. The proof has four steps.
\begin{enumerate}
\item \emph{Beta values are curve periods.} For positive integers $a$, $b$ and $q$, the number
$B(a/q,b/q)/q$ is the integral of the polynomial one-form $x^{a-1}y^b\,dx-x^ay^{b-1}\,dy$ along a real arc
of the affine Fermat curve $x^q+y^q=1$. That beta values are periods of Fermat curves is classical. We check
the statement against the exact definition of $F$. The arc is continuously differentiable in two pieces,
and the integrand is continuous, so no improper integral occurs (Lemma~\ref{lem:beta}).
\item \emph{Gamma monomials modulo $F$.} Up to rational factors, the products of beta values are exactly the
Gamma monomials with $\sum_im_ix_i\in\Z$. In particular $\Gamma(1/q)^q\in F$, and every Gamma monomial with
arguments in $q^{-1}\Z$ is a power of $\Gamma(1/q)$ times an element of $F$
(Lemma~\ref{lem:gammaq} and Proposition~\ref{prop:lattice}).
\item \emph{Powers.} If $\xi$ is real and irrational and $\xi^n\in F$, then $\mu(\xi)\le2n$. A good
approximation $p/q$ to $\xi$ gives the approximation $p^n/q^n$ to $\xi^n$ (Lemma~\ref{lem:power}).
\item \emph{Gamma values modulo periods.} OpenAI's Lean theorems show that $\xi$ is an element of
$\Frac(\cP)$ times $\Gamma(\bar s)$, where $\bar s\in(0,1]$ and $\bar s\equiv s\pmod1$, and that
$\Gamma(\bar s)$ has degree $n$ over $\Frac(\cP)$. So $\xi$ is transcendental when $n\ge2$, by OpenAI's theorems. We
also prove that $F\subseteq\Frac(\cP)$, which shows that $n$ is the least power of $\xi$ in $F$
(Section~\ref{sec:kz}).
\end{enumerate}
OpenAI's Lean formalization also contains a subspace theorem with coefficients in $F$ \cite{OpenAICurve}.
In Section~\ref{sec:algebraic} we use it to show that $\mu(\xi)\le d(d+1)$ for every real irrational $\xi$
of degree $d$ over $F$. This applies to all real numbers in the field generated over $F$ by the values
$\Gamma(a/q)$ with $q$ fixed.

Our bounds are not effective. Neither OpenAI's theorem as stated nor Roth's theorem bounds the
denominators of the exceptional approximations. The measures of Bruiltet, Basu and Du are effective.

\subsection{Organization and notation}
Section~\ref{sec:field} states OpenAI's definition of $F$ and theorem, and shows that beta values lie in $F$.
Section~\ref{sec:monomials} reduces Gamma monomials to beta values. Section~\ref{sec:kz} states OpenAI's
theorems on Gamma values modulo periods, proves $F\subseteq\Frac(\cP)$, and computes the degree of a Gamma
monomial over $\Frac(\cP)$. Section~\ref{sec:proofs} proves the theorem and its corollaries.
Section~\ref{sec:examples} discusses further examples and the companion papers. Section~\ref{sec:algebraic}
treats algebraic elements over $F$.

Throughout, $\Qbar$ is the algebraic closure of $\Q$ in $\C$. For a positive integer $q$ we write
$\Lambda_q=q^{-1}\Z\setminus\Z_{\le0}$, the set of rational numbers with denominator dividing $q$ at which
$\Gamma$ is finite. The beta function is $B(x,y)=\Gamma(x)\Gamma(y)/\Gamma(x+y)$, defined when $x$, $y$ and
$x+y$ are not integers $\le0$. For $x,y>0$ it equals $\int_0^1t^{x-1}(1-t)^{y-1}\,dt$.

\section{The field of curve periods}\label{sec:field}

We state OpenAI's definition as it appears in the Lean source \cite{OpenAICurve}, in the definition
\lean{curvePeriodField}. Let $A$ be a commutative $\Qbar$-algebra that is smooth over $\Qbar$ and whose
module of K\"ahler differentials $\Omega_{A/\Qbar}$ has rank one at every prime of $A$. A \emph{path} on $A$
is a family $(c_s)_{s\in\R}$ of homomorphisms of $\Qbar$-algebras $c_s\colon A\to\C$ with three properties.
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item For every $f\in A$ the function $s\mapsto c_s(f)$ is continuous on $[0,1]$.
\item There is a partition $0=t_0<t_1<\cdots<t_k=1$ such that for every $f\in A$ the function
$s\mapsto c_s(f)$ is continuously differentiable on each interval $[t_{i-1},t_i]$.
\item $c_0(f)$ and $c_1(f)$ lie in $\Qbar$ for every $f\in A$.
\end{enumerate}
A \emph{one-form} is a finite list $\omega=((f_1,g_1),\ldots,(f_m,g_m))$ of pairs of elements of $A$,
written $\omega=\sum_jf_j\,dg_j$. Its pullback along the path is the function
\[
 \omega_c(s)=\sum_{j=1}^mc_s(f_j)\,\frac{d}{ds}c_s(g_j).
\]
For one-forms $\omega_1,\ldots,\omega_k$ the iterated integrals are defined recursively by $I(\,;t)=1$ and
\[
 I(\omega_1,\omega_2,\ldots,\omega_k;t)=\int_0^t\omega_{1,c}(s)\,I(\omega_2,\ldots,\omega_k;s)\,ds .
\]
The \emph{field of curve periods} $F$ is the subfield of $\C$ generated over $\Qbar$ by all numbers
$I(\omega_1,\ldots,\omega_k;1)$, for all such $A$, paths $c$ and one-forms $\omega_1,\ldots,\omega_k$. For
$k=1$ the number $I(\omega;1)$ is the line integral of $\omega$ along the path.

\begin{theorem}[OpenAI {\cite{OpenAICurve}}]\label{thm:openai}
Every irrational real number in $F$ has irrationality exponent $2$.
\end{theorem}

This is the Lean theorem \lean{irrationality_exponent} in the namespace
\lean{OAI.NumberTheory.Transcendence.CurvePeriods}. Its
statement defines the exponent as the supremum of the real numbers $w$ such that, for infinitely many $q$,
some integer $p$ satisfies $\xi\ne p/q$ and $|\xi-p/q|<q^{-w}$. For each $q$ only finitely many $p$ satisfy
$|\xi-p/q|<1$, so this supremum is the exponent defined in Section~\ref{sec:intro}. Since $\Qbar\subset F$,
Theorem~\ref{thm:openai} contains Roth's theorem.

The beta values at rational points with positive numerators lie in $F$. That they are periods of Fermat
curves is classical. We give the proof in the form required by the definition.

\begin{lemma}\label{lem:beta}
For all positive integers $a$, $b$ and $q$, the number $B(a/q,b/q)$ lies in $F$.
\end{lemma}

\begin{proof}
Let $f=x^q+y^q-1\in\Qbar[x,y]$ and $A=\Qbar[x,y]/(f)$.

\emph{The algebra.} In $\Qbar[x,y]$ we have
\[
 x\frac{\partial f}{\partial x}+y\frac{\partial f}{\partial y}-qf=q.
\]
So $f$ and its two partial derivatives generate the unit ideal. By the Jacobian criterion $A$ is smooth over
$\Qbar$. The module $\Omega_{A/\Qbar}$ is the quotient of $A\,dx\oplus A\,dy$ by the submodule generated by
$x^{q-1}\,dx+y^{q-1}\,dy$. The $A$-linear map $u\,dx+v\,dy\mapsto xu+yv$ sends this generator to
$x^q+y^q=1$. Hence the submodule is a free direct summand of rank one, and $\Omega_{A/\Qbar}$ is projective of
rank one at every prime of $A$.

\emph{The path.} Let $\theta=2^{-1/q}$. Define $P\colon\R\to\R^2$ by
\[
 P(s)=\begin{cases}
 \bigl(2\theta s,\,(1-(2\theta s)^q)^{1/q}\bigr), & 0\le s\le1/2,\\[2pt]
 \bigl((1-(2\theta(1-s))^q)^{1/q},\,2\theta(1-s)\bigr), & 1/2\le s\le1,
 \end{cases}
\]
with $P(s)=P(0)$ for $s<0$ and $P(s)=P(1)$ for $s>1$. Both formulas give $(\theta,\theta)$ at $s=1/2$.
On each of the two closed intervals the quantity under the $q$th root lies in $[1/2,1]$, so both
coordinates of $P$ are continuously differentiable there. Every point $P(s)$ lies on the curve $x^q+y^q=1$.
Let $c_s\colon A\to\C$ be evaluation at $P(s)$. Each $g\in A$ is a polynomial in the coordinates, so
$s\mapsto c_s(g)$ is continuous on $[0,1]$ and continuously differentiable on $[0,1/2]$ and
$[1/2,1]$. The endpoints $P(0)=(0,1)$ and $P(1)=(1,0)$ are algebraic, so $c_0$ and $c_1$ take values in
$\Qbar$. Thus $c$ is a path in the sense of (P1)--(P3).

\emph{The integral.} Since $a,b\ge1$, the one-form
\[
 \omega=x^{a-1}y^b\,dx-x^ay^{b-1}\,dy
\]
has polynomial coefficients. On $[0,1/2]$ we use $u=2\theta s\in[0,\theta]$ as the variable. There
$y=(1-u^q)^{1/q}$ and $dy/du=-u^{q-1}y^{1-q}$, so the pullback of $\omega$ is
\[
 \bigl(u^{a-1}y^b+u^{a+q-1}y^{b-q}\bigr)\,du=u^{a-1}y^{b-q}(y^q+u^q)\,du=u^{a-1}(1-u^q)^{b/q-1}\,du .
\]
As $u$ runs from $0$ to $\theta$, this piece contributes the first integral below. On $[1/2,1]$ we use
$v=2\theta(1-s)$, which decreases from $\theta$ to $0$. There $x=(1-v^q)^{1/q}$, and the same computation
shows that the pullback of $\omega$ is $-v^{b-1}(1-v^q)^{a/q-1}\,dv$. As $v$ runs from $\theta$ to $0$, this
piece contributes the second integral below. The substitutions $t=u^q$ and $t=1-v^q$ give
\begin{gather*}
 \int_0^\theta u^{a-1}(1-u^q)^{b/q-1}\,du=\frac1q\int_0^{1/2}t^{a/q-1}(1-t)^{b/q-1}\,dt,\\
 \int_0^\theta v^{b-1}(1-v^q)^{a/q-1}\,dv=\frac1q\int_{1/2}^1t^{a/q-1}(1-t)^{b/q-1}\,dt .
\end{gather*}
The integrand $\omega_c(s)$ is bounded and continuous except at $s=1/2$, and its value at that point does
not affect the integral. Adding the two pieces gives
\[
 I(\omega;1)=\frac1q\int_0^1t^{a/q-1}(1-t)^{b/q-1}\,dt=\frac1qB\Bigl(\frac aq,\frac bq\Bigr).
\]
Hence $B(a/q,b/q)=q\,I(\omega;1)\in F$.
\end{proof}

For example $\pi=B(1/2,1/2)$ lies in $F$. Theorem~\ref{thm:openai} therefore contains OpenAI's earlier result
$\mu(\pi)=2$ \cite{OpenAIPi2026}.

\section{Gamma monomials}\label{sec:monomials}

We now express every Gamma monomial with arguments in $\Lambda_q$ through the single value $\Gamma(1/q)$ and
the beta values $\beta_j=B(1/q,j/q)$, $1\le j\le q-1$. These beta values are positive real numbers and lie in
$F$ by Lemma~\ref{lem:beta}. We write $F^\times=F\setminus\{0\}$.

\begin{lemma}\label{lem:gammaq}
Let $q\ge1$ and $T=\Gamma(1/q)$. Then
\begin{equation}\label{eq:Tq}
 T^q=\prod_{j=1}^{q-1}\beta_j\in F^\times .
\end{equation}
For every $x\in\Lambda_q$ the number $\Gamma(x)\,T^{-qx}$ is a nonzero rational multiple of a product of
integer powers of $\beta_1,\ldots,\beta_{q-1}$. In particular $\Gamma(x)\,T^{-qx}\in F^\times$.
\end{lemma}

\begin{proof}
For $1\le j\le q-1$ we have $\beta_j=T\,\Gamma(j/q)/\Gamma((j+1)/q)$. The product of these identities for
$j=1,\ldots,c-1$ telescopes to
\begin{equation}\label{eq:telescope}
 \Gamma(c/q)=T^c\prod_{j=1}^{c-1}\beta_j^{-1}\qquad(1\le c\le q).
\end{equation}
For $c=q$ the left side is $\Gamma(1)=1$, and this is \eqref{eq:Tq}. Let $R$ be the set of $x\in\Lambda_q$
for which the second assertion holds. By \eqref{eq:telescope}, $R$ contains $c/q$ for $1\le c\le q$. Let
$x\in\Lambda_q$ with $x+1\in\Lambda_q$. From $\Gamma(x+1)=x\Gamma(x)$ we get
\[
 \Gamma(x+1)\,T^{-q(x+1)}=x\,\Gamma(x)\,T^{-qx}\cdot T^{-q}.
\]
Here $x$ is a nonzero rational number and $T^{-q}=\prod_j\beta_j^{-1}$. So $x\in R$ if and only if $x+1\in
R$. Every element of $\Lambda_q$ is joined to some $c/q$ with $1\le c\le q$ by such steps inside
$\Lambda_q$, so $R=\Lambda_q$.
\end{proof}

A beta value is itself a Gamma monomial. The next proposition shows that, as expressions, the Gamma
monomials obtained from beta values are exactly those with $\sum_im_ix_i\in\Z$.

\begin{proposition}\label{prop:lattice}
Let $x_1,\ldots,x_r\in\Q\setminus\Z_{\le0}$ have common denominator $q$, let $m_1,\ldots,m_r\in\Z$, and put
$s=\sum_im_ix_i$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\prod_i\Gamma(x_i)^{m_i}=\Gamma(1/q)^{qs}\cdot\phi$ with $\phi\in F^\times$.
\item If $s\in\Z$, then $\prod_i\Gamma(x_i)^{m_i}$ is a nonzero rational multiple of a product of integer
powers of the beta values $B(1/q,j/q)$, $1\le j\le q-1$.
\item Conversely, every beta value $B(x,y)$ is the Gamma monomial $\Gamma(x)\Gamma(y)\Gamma(x+y)^{-1}$, for
which $s=x+y-(x+y)=0$.
\end{enumerate}
So, up to rational factors, the products of beta values are exactly the Gamma monomials with $s\in\Z$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:gammaq}, $\Gamma(x_i)=T^{qx_i}\phi_i$ with $\phi_i\in F^\times$, where $T=\Gamma(1/q)$.
Multiplying gives (i) with $\phi=\prod_i\phi_i^{m_i}$. If $s\in\Z$, then $T^{qs}=(T^q)^s$ is a product of
integer powers of the $\beta_j$ by \eqref{eq:Tq}. Together with the explicit form of $\phi_i$ in
Lemma~\ref{lem:gammaq} this gives (ii). Part (iii) is the definition of $B$.
\end{proof}

In terms of exponent vectors the proposition reads as follows. Reduce every argument to $(0,1]$ by the
functional equation, drop $\Gamma(1)=1$, and write a Gamma monomial as $\prod_{c=1}^{q-1}\Gamma(c/q)^{m_c}$
with $m\in\Z^{q-1}$. Let $\varphi(m)=\sum_cc\,m_c\bmod q$, so that $s\equiv\varphi(m)/q\pmod1$. The beta
value $B(a/q,b/q)$ has the exponent vector $e_a+e_b-e_{a+b}$, with indices modulo $q$ and $e_0=0$. These
vectors lie in $\ker\varphi$, and they generate it. Indeed, \eqref{eq:telescope} shows that $e_c-ce_1$ lies
in their span, and \eqref{eq:Tq} shows that $qe_1$ does. Every $m\in\ker\varphi$ equals
$\sum_cm_c(e_c-ce_1)+\bigl(\sum_cc\,m_c\bigr)e_1$, and $\sum_cc\,m_c$ is divisible by $q$.

\section{Gamma values modulo periods}\label{sec:kz}

We use the Kontsevich--Zagier periods \cite{KontsevichZagier} in the form formalized by OpenAI
\cite{OpenAIKZ}. A \emph{real period} is a real number equal to an absolutely convergent integral of a
rational function over a domain in some $\R^m$ defined by finitely many polynomial inequalities, where all
polynomials have real algebraic coefficients. Let $\cP$ be the $\Qbar$-subalgebra of $\C$ generated by the real
periods, and let $\Frac(\cP)\subseteq\C$ be its field of fractions. These are \lean{periodRing} and
\lean{periodField} in the file \lean{MumfordTate/KZ/Defs.lean}, lines 66--80, of the formalization. The Lean
source calls $\Frac(\cP)$ simply $K$. The number $\pi$, the area of the unit disc, lies in $\cP$. For
$d\in\Q/\Z$ let $\langle d\rangle\in(0,1]$ be its representative.

\begin{theorem}[OpenAI {\cite{OpenAIKZ}}]\label{thm:kz}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $a_1,\ldots,a_k$ be rational numbers, none of them an integer $\le0$, with $a_1+\cdots+a_k\in\Z$.
Then $\Gamma(a_1)\cdots\Gamma(a_k)\in\cP$.
\item If $d\in\Q/\Z$ and $d\ne0$, then $\Gamma(\langle d\rangle)\notin\Frac(\cP)$.
\item For every $a\in\Q\setminus\Z_{\le0}$ the degree $[\Frac(\cP)(\Gamma(a)):\Frac(\cP)]$ is the
denominator of $a$.
\item The numbers $\Gamma(\langle d\rangle)$, $d\in\Q/\Z$, are linearly independent over $\Frac(\cP)$.
\end{enumerate}
\end{theorem}

These are Lean statements in the namespace \lean{OAI.NumberTheory.Transcendence.KZ.Gamma}, in the folder
\lean{MumfordTate/KZ}. There $\Gamma$ at a rational point $a$ is \texttt{gamma a}, defined as
\texttt{Complex.Gamma a} (\lean{GammaDefs.lean}, line~21), and $\Gamma(\langle d\rangle)$ is \texttt{g d}
(\lean{Gamma.lean}, lines 129 and~139). Part~(i) is the theorem \lean{product} (\lean{Gamma.lean},
lines 190--191), stated for any finite list of rationals with integer sum. Part~(ii) is the class
\lean{Lower} (\lean{Gamma.lean}, lines 230--231). Part~(iii) is the lemma \lean{degree}
(\lean{Extension.lean}, line~248), stated for every $a\in\Q$, and part~(iv) is the lemma
\lean{linearIndependent_g} (\lean{Extension.lean}, line~204). Part~(i) is proved under the instance
\lean{SA.QE}, quantifier elimination for the real field. Parts (iii) and (iv) are proved under \lean{SA.QE}
and \lean{Lower}. The class
\lean{Lower} is proved from \lean{SA.QE} and from a function on $\cP\setminus\{0\}$ that adds on products and
takes the value $1$ at $\pi$. The theorems \lean{Gamma.Lower.assembled} and \lean{Gamma.Result.assembled} in
\lean{Proofs/PeriodComparison.lean}, lines 314 and~320, supply these inputs.

To use Theorem~\ref{thm:kz} together with Theorem~\ref{thm:openai} we need $F\subseteq\Frac(\cP)$. That
iterated integrals on algebraic curves are periods is standard. We give a proof adapted to the definitions
of Section~\ref{sec:field} and of $\cP$.

\begin{proposition}\label{prop:FinK}
Every number $I(\omega_1,\ldots,\omega_k;1)$ in the definition of $F$ lies in $\cP$. Hence
$F\subseteq\Frac(\cP)$.
\end{proposition}

\begin{proof}
Let $A$, $c$ and $\omega_1,\ldots,\omega_k$ be as in Section~\ref{sec:field}. Choose generators
$x_1,\ldots,x_N$ of the $\Qbar$-algebra $A$, which is finitely generated because it is smooth. Evaluation at them identifies the set $X$ of homomorphisms of
$\Qbar$-algebras $A\to\C$ with an algebraic subset of $\C^N$ defined by polynomials with algebraic
coefficients. Since $A$ is smooth and $\Omega_{A/\Qbar}$ has rank one, $X$ is a Riemann surface, and each
$\omega_j$ is a holomorphic one-form on it. The path $c$ is a continuous path $\gamma\colon[0,1]\to X$,
continuously differentiable on the pieces of a partition, from $P_0=\gamma(0)$ to $P_1=\gamma(1)$. Both
endpoints have algebraic coordinates.

\emph{Homotopy invariance.} Put $J_{k+1}=1$ and $J_j(t)=I(\omega_j,\ldots,\omega_k;t)$ for $j\le k$. The
definition gives $J_j(0)=0$ and $J_j'(t)=\omega_{j,c}(t)J_{j+1}(t)$ on each piece. On a simply connected open
subset of $X$ the system $dG_j=G_{j+1}\,\omega_j$ $(1\le j\le k)$, $G_{k+1}=1$, has a unique holomorphic
solution with given values at one point. It is found by integration from $j=k$ down to $j=1$, since
holomorphic one-forms on a simply connected Riemann surface have primitives. Along each piece of $\gamma$ the
functions $G_j(\gamma(t))$ satisfy the same linear differential equations as the $J_j(t)$. So the $J_j$ are
the analytic continuation along $\gamma$ of the solution with $G_j(P_0)=0$ for $j\le k$. By the monodromy
theorem, $I(\omega_1,\ldots,\omega_k;1)=J_1(1)$ depends only on the homotopy class of $\gamma$ with fixed
endpoints.

\emph{An algebraic path.} At each point of $X$ some $g\in A$ has a nonzero differential, because
$\Omega_{A/\Qbar}$ is generated by the differentials $dg$ and has rank one. Such a $g$ maps a neighborhood of
the point biholomorphically onto an open disc. By compactness there are $0=s_0<s_1<\cdots<s_m=1$, open sets
$U_1,\ldots,U_m\subseteq X$ and elements $g_1,\ldots,g_m\in A$ such that $\gamma([s_{i-1},s_i])\subseteq U_i$
and $g_i$ maps $U_i$ biholomorphically onto an open disc $D_i$. For $0<i<m$ choose a small disc $V_i\subseteq
U_i\cap U_{i+1}$ around $\gamma(s_i)$, and a point $Q_i\in V_i$ with $g_i(Q_i)\in\Q(\sqrt{-1})$. Put $Q_0=P_0$
and $Q_m=P_1$. Each $Q_i$ has algebraic coordinates. Indeed, $Q_i$ is an isolated point of the algebraic set
$\{g_i=g_i(Q_i)\}$, because $g_i$ is injective on $U_i$. This set is defined over $\Qbar$, and an isolated point of a set defined over the algebraically closed field $\Qbar$ is a $\Qbar$-point. Let $\lambda_i$ be the path in $U_i$ from $Q_{i-1}$ to
$Q_i$ that $g_i$ maps to the segment from $a_i=g_i(Q_{i-1})$ to $b_i=g_i(Q_i)$. Let $\eta_i$ be a path in $V_i$ from $\gamma(s_i)$ to $Q_i$, with $\eta_0$ and $\eta_m$ constant. Each $U_i$ is simply connected, so the path $\eta_{i-1}^{-1}\gamma|_{[s_{i-1},s_i]}\eta_i$ in $U_i$ is homotopic to $\lambda_i$ with fixed endpoints. Hence the composed path $\lambda=\lambda_1\cdots\lambda_m$ is homotopic to $\gamma$
with fixed endpoints. So the iterated integral along $\gamma$ equals the one along $\lambda$.

\emph{A semialgebraic integral.} Identify $\C^N$ with $\R^{2N}$. Let $S_i$ be the set of points $P\in X$ with
$g_i(P)$ on the segment $[a_i,b_i]$. It is defined by polynomial equations and inequalities with real
algebraic coefficients. Its intersection with $U_i$ is the image $C_i$ of $\lambda_i$, which is compact.
Cover $C_i$ by finitely many open boxes with rational corners whose intersections with $X$ lie in $U_i$, and
let $W_i$ be their union. Then $C_i=S_i\cap W_i$. So $\lambda_i(t)$ is the unique point $P\in S_i\cap W_i$
with $g_i(P)=(1-t)a_i+tb_i$, and $\lambda_i$ and its derivative are definable in the ordered field $\R$ over
the real algebraic numbers. Parametrize $\lambda$ on $[0,1]$ by these pieces. Unwinding the recursive
definition gives
\[
 I(\omega_1,\ldots,\omega_k;1)=\int_{1\ge t_1\ge\cdots\ge t_k\ge0}\ \prod_{j=1}^k\omega_{j,\lambda}(t_j)\,
 dt_1\cdots dt_k .
\]
The real and imaginary parts of the integrand, extended by zero outside the simplex and at the finitely many
points where $\lambda$ is not differentiable, are bounded definable functions with compact support. OpenAI's lemma \lean{isRealPeriodIn_integral} (\lean{Ring.lean}, lines
66--67) states that the integral of an integrable function on $\R^m$ that is definable over the real
algebraic numbers is a real period. So the real and imaginary parts of $I(\omega_1,\ldots,\omega_k;1)$ are
real periods, and the number lies in $\cP$ by the lemma \lean{mem_periodRing} (\lean{Ring.lean},
line~165). Since $F$ is generated over $\Qbar$ by these numbers, $F\subseteq\Frac(\cP)$.
\end{proof}

Theorem~\ref{thm:kz} determines every Gamma monomial modulo $\Frac(\cP)$.

\begin{lemma}\label{lem:kzmono}
Let $x_1,\ldots,x_r\in\Q\setminus\Z_{\le0}$ and $m_1,\ldots,m_r\in\Z$. Put $M=\prod_i\Gamma(x_i)^{m_i}$ and
$s=\sum_im_ix_i$, let $n$ be the denominator of $s$, and let $\bar s\in(0,1]$ with $\bar s\equiv s\pmod1$.
Then $M/\Gamma(\bar s)\in\Frac(\cP)^\times$, and $M$ has degree $n$ over $\Frac(\cP)$. In particular
$M^k\notin\Frac(\cP)$ for $1\le k<n$.
\end{lemma}

\begin{proof}
Factors with $x_i$ a positive integer are positive rational numbers. We move them into a constant factor,
which changes $s$ by an integer. For the remaining $x_i$ with $m_i<0$ we use the reflection formula
$\Gamma(x)^{-1}=\pi^{-1}\sin(\pi x)\,\Gamma(1-x)$, where $\sin(\pi x)$ is a nonzero algebraic number. This gives
\[
 M=\beta\,\pi^{-N}\prod_{j=1}^L\Gamma(y_j),
\]
where $\beta$ is a nonzero algebraic number and $N$ is the sum of $|m_i|$ over these $i$. The list $y_1,\ldots,y_L$ contains
$x_i$ repeated $m_i$ times when $m_i>0$, and $1-x_i$ repeated $|m_i|$ times when $m_i<0$. Hence
$y_1+\cdots+y_L\equiv s\pmod1$, and no $y_j$ is an integer $\le0$. If $s\in\Z$, then $\bar s=1$, and
Theorem~\ref{thm:kz}(i) gives $\prod_j\Gamma(y_j)\in\cP$. Since $\pi\in\cP$, we get $M\in\Frac(\cP)$. If
$s\notin\Z$, we add $y_0=1-\bar s\in(0,1)$ to the list. Now the sum is an integer, and
Theorem~\ref{thm:kz}(i) gives $\Gamma(1-\bar s)\prod_j\Gamma(y_j)\in\cP$. With
$\Gamma(\bar s)\Gamma(1-\bar s)=\pi/\sin(\pi\bar s)$ this gives
\[
 \frac M{\Gamma(\bar s)}=\beta\,\pi^{-N-1}\sin(\pi\bar s)\,\Gamma(1-\bar s)\prod_{j=1}^L\Gamma(y_j)
 \in\Frac(\cP).
\]
In both cases $M/\Gamma(\bar s)$ is nonzero. So $\Frac(\cP)(M)=\Frac(\cP)(\Gamma(\bar s))$, and
Theorem~\ref{thm:kz}(iii) gives the degree $n$, the denominator of $\bar s$. For $1\le k<n$ the monomial
$M^k$ has the sum $ks$, whose denominator is at least $2$. So $M^k$ has degree at least $2$ over
$\Frac(\cP)$.
\end{proof}

\section{Proof of the theorem}\label{sec:proofs}

The last step passes an exponent bound from a power of $\xi$ to $\xi$.

\begin{lemma}\label{lem:power}
Let $\xi$ be a real irrational number and $n$ a positive integer with $\xi^n\in F$. Then $\mu(\xi)\le2n$.
\end{lemma}

\begin{proof}
Put $\eta=\xi^n$. If $\eta$ is rational, then $\xi$ is a real algebraic irrational number. It lies in
$\Qbar\subset F$, and Theorem~\ref{thm:openai} gives $\mu(\xi)=2\le2n$. Assume that $\eta$ is irrational. Then
$\mu(\eta)=2$ by Theorem~\ref{thm:openai}.

Let $w<\mu(\xi)$ with $w>0$. There are infinitely many integers $q\ge1$ for which some integer $p$ satisfies
$|\xi-p/q|<q^{-w}$. For large $q$ such a $p$ has $|p/q|\le|\xi|+1$, and the mean value theorem gives
\[
 \left|\eta-\frac{p^n}{q^n}\right|\le n(|\xi|+1)^{n-1}\left|\xi-\frac pq\right|<C\,(q^n)^{-w/n},
\]
with $C=n(|\xi|+1)^{n-1}$. The left side is nonzero because $\eta$ is irrational. Let $w'<w/n$. For all
large $q$ we have $C(q^n)^{-w/n}<(q^n)^{-w'}$. So $0<|\eta-p^n/q^n|<(q^n)^{-w'}$ for infinitely many
denominators $q^n$, and $\mu(\eta)\ge w'$. Since $w'<w/n$ was arbitrary, $w/n\le\mu(\eta)=2$. Since $w<\mu(\xi)$ was
arbitrary, $\mu(\xi)\le2n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $q$ be a common denominator of $x_1,\ldots,x_r$ and $T=\Gamma(1/q)$. By
Proposition~\ref{prop:lattice}(i), $\xi=\alpha\,T^{qs}\phi$ with $\phi\in F^\times$. Since $ns$ is an
integer,
\[
 \xi^n=\alpha^n\,(T^q)^{ns}\,\phi^n .
\]
Here $\alpha^n\in\Qbar\subset F$ and $T^q\in F^\times$ by \eqref{eq:Tq}. Hence $\xi^n\in F$. The number $\xi$
is real, because $\alpha$ is real and $\Gamma$ is real on $\Q\setminus\Z_{\le0}$. Since
$\alpha\in\Qbar^\times\subseteq\Frac(\cP)$, Lemma~\ref{lem:kzmono} shows that $\xi$ has degree $n$ over
$\Frac(\cP)$ and that $\xi^k\notin\Frac(\cP)$ for $1\le k<n$. By Proposition~\ref{prop:FinK}, $\xi^k\notin F$
for these $k$. This proves~(a).

If $s\notin\Z$, then $n\ge2$ and $\xi\notin\Frac(\cP)$. Since $\Qbar\subseteq\Frac(\cP)$, the number $\xi$ is
transcendental. In particular it is irrational, and Lemma~\ref{lem:power} gives $\mu(\xi)\le2n$. This
proves~(b). If $s\in\Z$, then $n=1$ and $\xi\in F$. If $\xi$ is irrational, Theorem~\ref{thm:openai} gives
$\mu(\xi)=2$. This proves~(c).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:single}]
Take $r=1$, $x_1=x$, $m_1=1$ and $\alpha=1$. Then $s=x\notin\Z$ and $n=q\ge2$, and
Theorem~\ref{thm:main}(b) gives both assertions. For $q\in\{2,3,4,6\}$ the transcendence of $\Gamma(x)$ was
known before, by the theorems of Lindemann and Chudnovsky recalled in Section~\ref{sec:intro} and the
reflection formula.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:two}]
(a) Let $x,y\in\Q\setminus\Z$ with $x+y\notin\Z_{\le0}$. The monomial $\Gamma(x)\Gamma(y)\Gamma(x+y)^{-1}$ has
$s=0$. If $x+y\notin\Z$, then $B(x,y)$ is transcendental by Schneider's theorem. If $x+y=k$ is a positive
integer, then $B(x,y)=\Gamma(x)\Gamma(k-x)/(k-1)!$ is a nonzero rational multiple of
$\Gamma(x)\Gamma(1-x)=\pi/\sin(\pi x)$. This number is transcendental by Lindemann's theorem, because
$\sin(\pi x)$ is a nonzero algebraic number. Theorem~\ref{thm:main} gives $\mu(B(x,y))=2$.

(b) With $\sqrt\pi=\Gamma(1/2)$, the numbers $\Gamma(1/3)^3/\pi$ and $\Gamma(1/4)^4/\pi$ are Gamma monomials
with $s=1-1=0$. The substitution $t^4=u$ and the reflection formula give
\[
 \varpi=\frac12B\Bigl(\frac14,\frac12\Bigr)=\frac{\Gamma(1/4)^2}{2\sqrt{2\pi}}=2^{-3/2}\,\Gamma(1/4)^2\,\Gamma(1/2)^{-1},
\]
so that $\varpi^n=2^{-3n/2}\,\Gamma(1/4)^{2n}\,\Gamma(1/2)^{-n}$ is a Gamma monomial with $s=0$ for every integer
$n$. If $\alpha\varpi^n$ with $n\ne0$ were algebraic, then $\Gamma(1/4)^{4n}=(8\pi)^n\varpi^{2n}$ would give a
nontrivial algebraic relation between $\pi$ and $\Gamma(1/4)$. The same argument applies to $\Gamma(1/4)^4/\pi$
and, with $\Gamma(1/3)$ in place of $\Gamma(1/4)$, to $\Gamma(1/3)^3/\pi$. Chudnovsky's theorem excludes these
relations. So all the numbers in (b) are transcendental, and Theorem~\ref{thm:main} gives exponent $2$.

(c) Let $D<0$ be a fundamental discriminant, $\chi_D$ the Kronecker symbol, $w(D)$ the number of roots of
unity and $h(D)$ the class number of $\Q(\sqrt D)$. Cohen and Zudilin define
\begin{equation}\label{eq:CS}
 \CS(D)=\prod_{j=1}^{|D|}\Gamma\Bigl(\frac j{|D|}\Bigr)^{\chi_D(j)w(D)/(2h(D))}
\end{equation}
\cite[Definition~1.1]{CohenZudilin}. Each of the twenty numbers in \cite[Theorem~6.2]{CohenZudilin} has the
form $\alpha\CS(D)$, where $\alpha$ is a product of rational powers of positive integers. For the eight
discriminants in (c) we have $h(D)=1$, so the exponents $\chi_D(j)w(D)/2$ are integers. A direct computation
gives
\[
 \sum_{j=1}^{|D|}\chi_D(j)\,j=-\frac{2|D|}{w(D)}
\]
for these $D$, which is the class number formula for $h(D)=1$. Hence $s=-1$ for $\CS(D)$. The number
$\CS(D)$ is transcendental by the theorems of Chudnovsky and Nesterenko \cite{Chudnovsky1976,Nesterenko1996}, as recalled in
\cite[Section~1]{CohenZudilin}. Theorem~\ref{thm:main} gives $\mu(\alpha\CS(D))=2$.
\end{proof}

\section{Further examples and remarks}\label{sec:examples}

\emph{Quotients.} The quotient $\Gamma(1/3)/\Gamma(2/3)$ has $s=-1/3$. By Theorem~\ref{thm:main}(b) it is
transcendental and $\mu(\Gamma(1/3)/\Gamma(2/3))\le6$, which improves the bound $16.644$ of
\cite[Remark~6.3]{CohenZudilin}. In the same way $\Gamma(1/4)/\Gamma(3/4)$ has $s=-1/2$ and
$\mu(\Gamma(1/4)/\Gamma(3/4))\le4$.

\emph{Chowla--Selberg quotients of class number two.} The other nine numbers in
\cite[Theorem~6.2]{CohenZudilin} have $h(D)=2$, with $D=-15$, $-40$, $-51$, $-52$, $-88$, $-123$, $-148$, $-232$ or $-267$. The
exponents in \eqref{eq:CS} are then $\chi_D(j)/2$, and Theorem~\ref{thm:main} does not apply to $\CS(D)$
directly. It applies to $\CS(D)^2$, which has integer exponents and $s=-2$. So $(\alpha\CS(D))^2\in F$, and
Lemma~\ref{lem:power} gives $\mu(\alpha\CS(D))\le4$. This improves the bounds of \cite{CohenZudilin} for
$D=-15,-40,-51,-52$ and $-123$. For the other four discriminants their bounds are below $4$.

\begin{remark}\label{rem:elliptic}
Theorem~\ref{thm:openai} contains the theorems of the Chudnovskys on $\varpi$ and on real CM periods
\cite{Chudnovsky26,ChudCM26}. The lemniscate constant is a beta value by Corollary~\ref{cor:two}(b). Let $E$ be an elliptic curve over $\Qbar$, $O$ its
origin and $\omega$ a nonzero invariant differential defined over $\Qbar$. The affine curve $E\setminus\{O\}$
is smooth, and $\omega$ is regular on it. Every regular one-form on a smooth affine curve is a finite sum
$\sum_jf_j\,dg_j$ with $f_j,g_j$ in its coordinate ring, because the module of K\"ahler differentials is
generated by the differentials $dg$. A period of $\omega$ is an integral over a closed path in
$E(\C)\setminus\{O\}$. We may take this path continuously differentiable in pieces and based at an algebraic
point. So every period of $\omega$ lies in $F$. Nonzero periods are transcendental by Schneider's theorem
\cite{Schneider1937}. So every nonzero real period has irrationality exponent $2$, with or without complex
multiplication. This is Theorem~A of \cite{ChudCM26}, extended from $\Q$ to $\Qbar$ and from CM curves to all
curves.
\end{remark}

\emph{A singular value of the elliptic integral.} The beta value $B(1/8,3/8)=\Gamma(1/8)\Gamma(3/8)/\sqrt\pi$
has exponent $2$ by Corollary~\ref{cor:two}(a). By a classical evaluation recalled by Cohen and Zudilin
\cite[after Corollary~4.9]{CohenZudilin},
\[
 K\bigl(\sqrt{2\sqrt2-2}\bigr)=2^{-11/4}(1+\sqrt2)^{1/2}\,\frac{\Gamma(1/8)\Gamma(3/8)}{\sqrt\pi},
\]
where $K(k)=\int_0^1\bigl((1-t^2)(1-k^2t^2)\bigr)^{-1/2}dt$. So this complete elliptic integral is an
algebraic multiple of a beta value.

\begin{remark}\label{rem:conditional}
Theorem~\ref{thm:kz} was released with OpenAI's Lean formalization on 12 December 2026 \cite{OpenAIKZ}. On
13 December 2026 Stander \cite[Theorem~1]{Stander2026} gave a paper proof that a Gamma monomial
$\prod_i\Gamma(x_i)^{m_i}$ with $x_i\in\Q\setminus\Z_{\le0}$ and $m_i\in\Z$ has degree $n$ over
$\Frac(\cP)$. Zhang and Yang \cite[Corollary~6.1]{ZhangYang2026} proved this for $x_i\in(0,1)$. Both
arguments start from OpenAI's period orbit theorem \cite[Theorem~7.3]{OpenAIMono}. This is the degree
statement of Lemma~\ref{lem:kzmono}, which we deduce from the Lean theorems.
\end{remark}

\section{Algebraic elements over the field of curve periods}\label{sec:algebraic}

OpenAI's formalization also proves a subspace theorem whose linear forms have coefficients in $F$
\cite{OpenAICurve}. For algebraic coefficients this is Schmidt's subspace theorem \cite{Schmidt72}. We use the
case of integer points and archimedean forms only. For $x\in\Z^N$ let $\|x\|=\max_i|x_i|$.

\begin{theorem}[OpenAI {\cite{OpenAICurve}}]\label{thm:subspace}
Let $N\ge2$ and let $L_1,\ldots,L_N$ be linear forms in $N$ variables with coefficients in $F$ that are
linearly independent over $\C$. For every $\varepsilon>0$ there is a finite set of proper $\Q$-linear
subspaces of $\Q^N$ such that every nonzero $x\in\Z^N$ with
\[
 \prod_{i=1}^N|L_i(x)|\le\|x\|^{-\varepsilon}
\]
lies in one of them.
\end{theorem}

This is the Lean theorem \lean{integer_subspace} of the same namespace, with the empty set of primes. Its general form adds finitely many $p$-adic places with algebraic coefficients.

\begin{proposition}\label{prop:degree}
Let $\xi$ be a real irrational number that is algebraic of degree $d$ over $F$. Then $\mu(\xi)\le d(d+1)$.
\end{proposition}

\begin{proof}
Let $P(X)=\sum_{j=0}^dc_jX^j$ be the minimal polynomial of $\xi$ over $F$, with $c_d=1$. For integers $p$ and
$q\ge1$ let $v(p,q)\in\Z^{d+1}$ have coordinates $v_j=p^jq^{d-j}$, $0\le j\le d$. Consider the $d+1$ linear
forms $L_j(v)=v_j$ for $0\le j\le d-1$ and $L_d(v)=\sum_{j=0}^dc_jv_j$. Their coefficients lie in $F$, and
their determinant is $c_d=1$. So they are linearly independent over $\C$.

Suppose that $\mu(\xi)>d(d+1)$. Choose $w$ with $d(d+1)<w<\mu(\xi)$ and put
$\varepsilon=(w-d(d+1))/(2d)$. By the definition of $\mu(\xi)$ there are infinitely many $q\ge1$ with an
integer $p$ such that $|\xi-p/q|<q^{-w}$. Write $p/q$ in lowest terms as $p'/q'$. Then $q'\le q$ and
$|\xi-p'/q'|<q'^{-w}$. A fixed rational number $r$ arises in this way from only finitely many $q$, because
$q^{-w}>|\xi-r|>0$ bounds $q$. So infinitely many distinct reduced fractions $p/q$ satisfy
$|\xi-p/q|<q^{-w}$. Only finitely many of them have a bounded denominator. For those with $q$ large we have
$|p|\le(|\xi|+1)q$, and
\begin{gather*}
 \prod_{j=0}^{d-1}|L_j(v)|=\prod_{j=0}^{d-1}|p|^jq^{d-j}\le(|\xi|+1)^{d^2}q^{d^2},\\
 |L_d(v)|=q^d|P(p/q)|=q^d|P(p/q)-P(\xi)|\le C_1q^{d-w},
\end{gather*}
where $C_1$ bounds $|P'|$ on $[\xi-1,\xi+1]$. Moreover $v\ne0$ and $q^d\le\|v\|\le(|\xi|+1)^dq^d$. Hence
\[
 \prod_{j=0}^d|L_j(v)|\le C_2\,q^{d^2+d-w}=C_2\,q^{-2d\varepsilon}\le\|v\|^{-\varepsilon}
\]
for all large $q$, with $C_2$ independent of $q$. By Theorem~\ref{thm:subspace} the vectors $v(p,q)$ lie in
finitely many proper subspaces. Each proper subspace lies in a hyperplane $\sum_ja_jv_j=0$ with
$a\in\Q^{d+1}\setminus\{0\}$. Dividing by $q^d$ shows that $p/q$ is a root of the nonzero polynomial
$\sum_ja_jX^j$ of degree at most $d$. So only finitely many values $p/q$ occur. This contradicts the
infinitude of the fractions found above.
\end{proof}

For $d=1$ the proposition is Theorem~\ref{thm:openai}. For a radical it is weaker than Lemma~\ref{lem:power}:
if $\xi^n\in F$ and $\xi$ has degree $n$ over $F$, it gives $n(n+1)$ instead of $2n$. Its use is for
numbers that are not monomials.

\begin{corollary}\label{cor:field}
Let $q\ge1$ and let $K_q$ be the field generated over $F$ by the numbers $\Gamma(x)$, $x\in\Lambda_q$. Then
$[K_q:F]\le q$. Every real irrational $\xi\in K_q$ satisfies $\mu(\xi)\le d(d+1)\le q(q+1)$, where $d$ is the
degree of $\xi$ over $F$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:gammaq}, $K_q=F(\Gamma(1/q))$ and $\Gamma(1/q)^q\in F$. So $[K_q:F]\le q$, and the degree
$d$ of each $\xi\in K_q$ divides $[K_q:F]$. Proposition~\ref{prop:degree} gives the bound.
\end{proof}

For example $\Gamma(1/3)+\Gamma(1/4)$ lies in $K_{12}$. By Theorem~\ref{thm:kz}(iv) the numbers
$\Gamma(1)=1$, $\Gamma(1/3)$ and $\Gamma(1/4)$ are linearly independent over $\Frac(\cP)$. So
$\Gamma(1/3)+\Gamma(1/4)\notin\Frac(\cP)$, and this number is transcendental. Its irrationality exponent is
at most $156$.

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the paper. The proofs and the text
were produced with Claude Opus~5.5 and Claude Sonnet~5.5 (Anthropic), running in Claude Code. The paper rests on OpenAI's formal
proofs that irrational real curve periods have irrationality exponent $2$ and of the theorems on Gamma
values modulo periods.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}